\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=.95in,vmargin=.75in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{claim}{Claim}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\dinv}{dinv}
\DeclareMathOperator{\ides}{ides}

\newcommand{\PF}{\mathcal P}

\hypersetup{pdftitle={A bijective proof of q,t-symmetry in the shuffle theorem for paths under any line},
            pdfauthor={Graham Hawkes}}

\newcommand{\one}{\mathbf 1}

\begin{document}

\title{A bijective proof of \(q,t\)-symmetry\\
in the shuffle theorem for paths under any line}
\author{Graham Hawkes\\\small\href{mailto:grhmhwks@gmail.com}{\texttt{grhmhwks@gmail.com}}}
\date{}
\maketitle
\vspace{-2em}

\begin{abstract}
We construct an involution on parking functions for labelled paths under any line
with positive intercepts that interchanges area and dinv and preserves the inverse descent
set. For two lines admitting the same paths we give a bijection preserving
all three statistics.
\end{abstract}

\section*{AI Acknowledgment}
This paper represents a collaboration between the author and AI tools, namely Codex running
on GPT Astra 6.2 and 6.3.  The  idea to apply signed archives to this problem as well as the theory 
behind signed archives~\cite{HawkesDyck,HawkesMacdonald} is attributed to the author.
The details of how to apply that framework
to this particular problem were worked out in part by the author and in part by the AI with guidance from the author.  Significant 
improvements and simplifications to the original solution are mainly due to human review.  Nevertheless, the current 
version contains many directly AI produced arguments edited only for readability.  Future versions of this paper will continue to improve the readability and argumentation.

\section{Introduction}

\begin{definition}\label{def:cars}
Fix \(r,s>0\) such that \(p=s/r\) is irrational and consider the line
\(\mathcal L\) from \((r,0)\) to \((0,s)\). Set \(m=1+\lfloor r\rfloor\),
\(n=\lfloor s\rfloor\), \(H_0=0\) and \(H_i=\lfloor s-p(m-i)\rfloor\)
for \(1\le i\le m\). Define the \emph{slope word} \(b=(b_1,\ldots,b_m)\)
by \(b_i=H_i-H_{i-1}\). Define a \emph{car word} to be a word
\(c=c_1\cdots c_n\) using the letters \(1,\ldots,m\) satisfying
\[
 C_i:=\#\{k:c_k\le i\}\le H_i\qquad(0\le i\le m).
\]
Let \(\PF_{r,s}\) denote the set of car words. For \(c\in\PF_{r,s}\)
define the \emph{Dyck word} associated to \(c\) to be
\(a=(a_0,\ldots,a_m)\), where \(a_i=H_i-C_i\), and define
\(\area(c)=|a|\), where \(|\cdot|\) denotes the sum of the entries of a word.
\end{definition}

\begin{definition}\label{def:periodic}
Given a permutation \(\pi\) of \(1,\ldots,\ell\),
define the \emph{periodic word} associated to \(\pi\) to be the
infinite word \(P=\pi\pi\pi\cdots\).  Define a \emph{marked} periodic
word to be a periodic word with exactly one copy of $i$ underlined 
for each $1 \leq i \leq \ell$. Given a word $a$ of $\ell$ nonnegative 
integers and a periodic word $P$ form the marked version of $P$ by underlining the
$(a_i+1)$st appearance of $i$ in $P$. To \emph{raise} a marked periodic word 
at $i$ move the underline under an $i$ to the next $i$ to the right. 
\end{definition}

\begin{definition}\label{def:stats}
Let \(\pi\) be the permutation obtained by re-ordering
\(1,\ldots,m\) according to the value of the fractional part of
\(s-p(m-i)\), from smallest to largest. Define the
\emph{periodic word} $P$, of \(\mathcal L\) to be the periodic word associated to this permutation. 
For \(c\in\PF_{r,s}\) with associated Dyck word \(a=a_0,\ldots,a_m\), consider the marked
periodic word $\underline{P}$ associated to $a_1,\ldots,a_m$ and $P$. 

Initialize two lists $D = \varnothing =E$.  Read the car word from left to right.  Each time you read 
an $i$ raise $\underline{P}$ at $i$ and append the number of underlined entries greater than $i$ that the 
underline passed to the list $D$. Append the position that the underline was removed from to $E$.  
Define $\dinv(c)$ to be the sum of the entries of $D$ and $\ides(c)$ to be the positions of 
the ascents in $E$.    

\end{definition}

\begin{theorem}\label{th:main}
There is an involution on \(\PF_{r,s}\) interchanging
\(\area\) and \(\dinv\) and preserving \(\ides\).
\end{theorem}

\section{Proof}

\begin{definition}\label{def:block}
We ``add'' words of equal length component-wise and let \(\one\)
denote the word of all ones.
Let \(A=(A_1,\ldots,A_\ell)\) be a word of nonnegative integers
and fix a permutation \(\pi\) of \(1,\ldots,\ell\).
Let \(P\) be the periodic word associated to \(\pi\) and
\(\underline P\) its marked version associated to \(A\).
Define a \emph{block} of size \(k\) to be a \(k\)-subset \(I\) of
\(\{1,\ldots,\ell\}\) and write \(A\pm I\) for the word obtained
by replacing \(A_i\) by \(A_i\pm1\) for each \(i\in I\).
We define the action of \(I\) on \((P,A)\) to be \((d,A+I)\), where $d$ is defined as follows:
Read from right to left the underlined letters in \(\underline P\)
that belong to \(I\). Use this word in place of the car word in
Definition~\ref{def:stats}. Let \(d\) be the resulting \(\dinv\).
We say that \(I\) takes \(A\) to \(A+I\).
\end{definition}

\begin{claim}\label{cl:chain}
Fix \(S\subseteq\{i:1\le i<n\}\) and let \(d_1,\ldots,d_k\)
be the lengths of the nonempty pieces obtained by cutting a word
of length \(n\) after the positions in \(S\). There is a dinv-preserving
bijection from car words with \(\ides(c)\subseteq S\)
to pairs consisting of a word \(A\) of \(m-1\) nonnegative integers
and a sequence of blocks of sizes \(d_1,\ldots,d_k\) on the periodic
word of \(\mathcal L\) taking
\[
                      (A,0)\quad\text{to}\quad b+(0,A).
\]
Moreover \(\area(c)=|A|\).
\end{claim}
\begin{proof}
Given \(c\) with Dyck word \(a\), set \(A=(a_1,\ldots,a_{m-1})\),
cut \(c\) at \(S\) and take the letters of each piece as a block.

Within each piece the entries of \(E\) are decreasing since
no two are equal. In particular, the letters of each piece are
distinct and appear underlined in reverse order in \(P\) just before
we read the piece. Also \(a_0=a_m=0\) and the number of times
we raise \(\underline P\) at \(i\) is
\(C_i-C_{i-1}=b_i+a_{i-1}-a_i\).
This gives the desired endpoint and shows conversely that reading
each block in the order specified in Definition~\ref{def:block}
gives a word with \(H_i-a_i\) letters less than or
equal to \(i\), i.e., a car word with Dyck word \(a\).
\end{proof}

\begin{claim}\label{cl:alpha}
For fixed \(A,\pi\) and \(k\ge0\) there is a bijection \(\alpha\)
from pairs of successive blocks on \(A\) of sizes \(k,1\)
to pairs of sizes \(1,k\) that preserves the final word and dinv.
\end{claim}
\begin{proof}
Let \(I,\{i\}\) be the two blocks. If \(i\in I\) simply
interchange the blocks. Otherwise circle the \(k+1\)
underlined entries belonging to \(I\cup\{i\}\) in \(P\)
marked according to \(A\). Count distances in \(P\), including
uncircled positions. Place your right finger on the
circled \(i\) and your left finger on the leftmost circle
less than \(\ell\) positions from it (possibly
the same circle). As long as the next circle to the right
of your right finger is less than \(\ell\) positions from
your left finger, move each finger one circle to the right.
When you stop, take the letter under your left finger as
the singleton and the other circled letters as the second
block. Since your right finger is now on the rightmost
circle less than \(\ell\) positions from your left finger,
exchanging the words ``left'' and ``right'' throughout the
instructions gives the inverse.

Now during a block no two of its underlines pass one another.
Thus if \(i\in I\) each pair of underlines passes at most
once and its contribution is determined by the initial and final
positions of the two underlines. Otherwise we need only keep track
of the pairs which pass twice, each giving one dinv. Before applying
\(\alpha\), count one such pair for each circled letter less than
\(\ell\) positions to the left of the original singleton.
Afterwards, count one for each circled letter less than \(\ell\)
positions to the right of the new singleton. These counts agree
since each move advances both fingers by one circle.
\end{proof}

\begin{definition}\label{def:match}
Let \(X\) and \(Y\) be finite sets equipped with sign, area and
dinv and let \(X^+\) and \(X^-\) denote the positive and negative
parts of \(X\), and similarly for \(Y\). Define a \emph{signed
matching} between \(X\) and \(Y\) to be a bijection preserving area and dinv
\[
                  X^+\sqcup Y^-\longrightarrow X^-\sqcup Y^+.
\]
On tuples we multiply signs and add statistics, taking
unspecified signs positive and unspecified statistics zero.
\end{definition}

\begin{definition}\label{def:fill}
Given \(A,\pi\) as above define a \emph{left expansion} of \(A\)
as follows. Start with a diagram with \(A_i\) boxes in row \(i\).
Fill the rows in the order \(\ell,\ldots,1\), from left to right
in each row. Before filling the first box mark \(P\) according
to \(A\). Each time you come to a box in row \(j\) move the
underline under \(j\) to the previous \(j\). Let \(h\) be the number
of underlined letters less than or equal to \(j\) in the first
period of \(P\). Enter any one of the letters
\[
              1,\ldots,j,\qquad 1',\ldots,(j-1)',\qquad
              \bar1,\ldots,\bar h.
\]
Each time you enter an \(i'\), add a box to the end of row \(i\)
and raise \(\underline P\) at \(i\).
\end{definition}

\begin{definition}\label{def:right}
Define a \emph{right expansion} in the same way, filling the
rows in the order \(1,\ldots,\ell\). In row \(j\) the choices are
\[
              j,\ldots,\ell,\qquad (j+1)',\ldots,\ell',\qquad
              \bar\ell,\ldots,\overline{\ell-h+1},
\]
where \(h\) now counts the underlined letters greater than or
equal to \(j\) in the first period.
\end{definition}

\begin{definition}\label{def:content}
For an expansion or a word on \(1,\ldots,\ell\) define its
\emph{content} to be the word of length \(\ell\) whose \(i\)th
entry is the number of ordinary \(i\)'s (neither primed nor
barred). Define the sign of an expansion to be
\((-1)^{\#\text{ primes}}\).
To compute the dinv of a left (resp.\ right) expansion, each time
you enter \(i'\) in row \(j\) count the underlined entries \(k\)
with \(i<k\le j\) (resp.\ \(j\le k<i\)) passed in raising
\(\underline P\) at \(i\). For each \(\bar i\) count \(i-1\)
(resp.\ \(\ell-i\)).
Let \(L(A)\) and \(R(A)\) denote the sets of left and right
expansions of \(A\), respectively, containing no barred letters.
\end{definition}

\begin{claim}\label{cl:gamma}
Fix \(A,\pi\). In a left or right expansion of \(A\) with content
\(u\) there are \(|A|-|u|\) barred letters. There is a signed
matching \(\gamma\) preserving content between the left expansions
of \(A\) and pairs consisting of a block \(I\) taking \(A\) to
\(B+\one\) and a filling in \(L(B)\), where \(B\) varies.
\end{claim}
\begin{proof}
Each prime adds one box, giving the first assertion. We prove
the second by induction on \(\ell\) and then on \(A_\ell\).
The empty diagram gives the initial case. If \(A_\ell=0\),
then \(\ell\) belongs to \(I\) and row \(\ell\) is empty.
Truncate \(A\) and \(B\) to length \(\ell-1\) and delete \(\ell\)
from \(\pi\) and \(I\). The result follows by induction,
since raising at \(\ell\) counts nothing and no other
underline passes the one under \(\ell\) during the block.

Otherwise set \(C=A-\{\ell\}\) and consider the two families of
triples \((\{i\},I,F)\) and \((I,\{i\},F)\). In each family the two
blocks take \(C\) to \(B+\one\) and \(F\in L(B)\), where \(B\)
varies. Applying
\(\alpha\) gives a bijection from the second family to
the first. Deleting the singleton from the members of
the first family with \(i=\ell\) gives the pairs of the
claim. Thus if we reverse the signs of the remaining members
of the first family and adjoin them to the second, it suffices
to match the resulting set with the left expansions of \(A\).

For each \(i<\ell\), by induction \(\gamma\) matches the
pairs \(I,F\) of the first family with the left expansions
of \(C+\{i\}\).
Inserting \(i'\) at the beginning of row \(\ell\)
gives all the expansions of \(A\) starting with
\(i'\), the prime contributing the dinv of the singleton
and supplying the minus sign.

For each ordinary or barred letter available in the first
box of row \(\ell\) we use \(\gamma\) on \(C\), inserting
this letter at the beginning of row \(\ell\) in the left
expansions of \(C\). Now take a block from \(C\) to
\(B+\one\) and a filling in \(L(B)\).
For an ordinary \(j\), following the block by \(\{\ell\}\)
and inserting \(j\) at the beginning of row \(\ell\) of
the filling gives all members of the second family with
\(i=\ell\) and row \(\ell\) of \(F\) starting with \(j\).
For \(\bar t\), mark \(P\) according to \(C\) and let \(i\) be the
\(t\)th underlined letter from the left in the first period.
Since \(C_i=0\), \(i\) belongs to the block. Removing \(i\)
from the block and raising at \(i\) afterwards gives all
members of the second family with this singleton and
\(i\notin I\). The \(t-1\) underlines initially to the left of \(i\)
pass it during the block. The underline under \(i\) passes them
during the singleton raise, giving the \(t-1\) extra dinv
of \(\bar t\).

The remaining members of the second family with \(i<\ell\)
pair off with those with \(i=\ell\) and row \(\ell\) of
\(F\) starting with a prime. Indeed, changing the singleton
from \(i\) to \(\ell\) and inserting \(i'\) at the beginning
of row \(\ell\) of \(F\) changes the sign and preserves dinv,
since the raise for \(i'\) is the original singleton raise shifted
one period to the left.

This gives \(\gamma\) by the involution principle of
Garsia--Milne~\cite{GM}, which we use throughout to compose
and cancel signed matchings.
\end{proof}

\begin{claim}\label{cl:switch}
Fix \(A,\pi\) and a position in row \(j\). Consider left expansions
of \(A\) in which this box contains \(i\) or \(i'\) for some \(i<j\)
and every box to its right contains \(j\). Suppose
on moving the underline back at this box the underlined \(j\)
precedes all smaller underlined letters. There is a sign-changing
involution preserving content and dinv on such
fillings in \(L(A)\). The same involution works if we allow
barred letters and require in addition that all the smaller
underlined letters be beyond the first period at this step. For
right expansions, replace each index \(i\) by \(\ell+1-i\)
throughout, including in \(\pi\).
\end{claim}
\begin{proof}
If the box contains \((j-1)'\), move the first entry of row
\(j-1\) into the box, deleting the first box in row \(j-1\).
Otherwise move the entry of the box to a new box at the
beginning of row \(j-1\) and write \((j-1)'\) in its place.

The \((j-1)'\) supplies the extra box in row \(j-1\).
On reaching this box, we return the underline under \(j-1\) to its
position just before we entered \((j-1)'\), so a barred
letter is impossible by
hypothesis. Since the intervening \(j\)'s only move the
underline under \(j\) farther to the left, the \((j-1)'\)
contributes nothing and the entry moved counts exactly
the same passages in either box.
\end{proof}

\begin{claim}\label{cl:phi}
Fix \(A,\pi\) and \(k\ge0\). There is a signed
matching \(\phi\) from pairs consisting of a block \(I\)
of size \(k\) on \(A\) and a filling in \(L(A+I)\) to
pairs consisting of a filling in \(L(A)\) and a \(k\)-subset
\(J\) of \(\{1,\ldots,\ell\}\). It preserves content if
in the second set we add \(J\) to the content of the filling.
\end{claim}
\begin{proof}
Translating all the underlines one period to the right
preserves the dinv of a block. Thus by \(\gamma\) applied to
\(A+\one\) the first set is matched with the left expansions
of \(A+\one\) having \(\ell-k\) barred letters.

Now when filling row \(j\) all smaller underlined letters are
still beyond the first period so the only possible barred
letter is a \(\bar1\) in the last box. Scan the last boxes of rows
\(\ell,\ldots,1\). Apply Claim~\ref{cl:switch} to the first whose
entry is neither its row index nor \(\bar1\).

In the remaining fillings delete the last box of every row
and take for \(J\) the indices \(j\) for which we deleted a
\(j\). This gives the second set, the inverse being to append
a \(j\) to row \(j\) for \(j\in J\) and a \(\bar1\) otherwise.
During the filling of the remaining boxes the underlines
involved in computing dinv are simply one period to the left
of their former positions.
\end{proof}

\begin{claim}\label{cl:eta}
For fixed \(B,\pi\) there is a content-preserving signed matching
\(\eta\) between the right expansions of \(B\) and pairs consisting
of a block \(I\) taking \(A\) to \(B\) and a filling in \(R(A)\),
where \(A\) varies.
\end{claim}
\begin{proof}
Apply \(\gamma\) to \(B\) replacing each index \(i\), including
in \(\pi\), by \(\ell+1-i\). Reverting to the original indices gives a
block taking \(B\) to \(A+\one\), counting smaller letters
instead of larger ones, and a filling in \(R(A)\).
Replace the block by its complement, which takes \(A\) to \(B\).
Applying the complement followed by the original block raises each
letter once, taking \(A\) to \(A+\one\). If \(i\) passes \(j\) in
the first block, then \(j\) passes \(i\) in the second, giving the
same dinv.
\end{proof}

\begin{definition}\label{def:array}
Define a \emph{footnote} to be a nonnegative integer \(a\)
possibly primed. Both \(a\) and \(a'\) have value \(a\)
and their sizes are \(a\) and \(a+1\), respectively. In an
array of footnotes let the row and column sums be taken by
size and define the sign to be \((-1)^{\#\text{ primes}}\).
For words \(u,v\) of \(\ell\) nonnegative integers let
\(\mathcal K(u,v)\) denote the set of upper triangular arrays of
footnotes with row sums \(u\), column sums \(v\) and
unprimed diagonal. Define the dinv of such an array to be
its number of primes.
\end{definition}

\begin{claim}\label{cl:column}
Fix \(u,v\) and \(\pi\). There is a signed matching \(\zeta\)
between \(\mathcal K(u,v)\) and pairs of fillings in \(L(A),R(A)\)
of contents \(u,v\), respectively, where \(A\) varies.
\end{claim}
\begin{proof}
We prove the claim by induction on \(\ell\), the result being
immediate for the empty array. Consider pairs of fillings
in \(L(A),R(A)\) together with a column of \(\ell\) footnotes.
Require that adding each size to the corresponding entry of
the left content give \(u\), and adding all the sizes to the
last entry of the right content give \(v\). Count no dinv
for the column. Find the lowest entry of positive size. If its size
is \(s\), switch between \(s\) and \((s-1)'\). This cancels all but
the pairs of the claim with a column of zeros.

Fix the word \(x\) of values in the column and let \(J\)
be the set of positions of the primes. For each \(A\),
applying \(\phi\) to the left fillings and subsets \(J\)
gives a signed matching with pairs consisting of a block
taking \(A\) to some \(B\) and a filling in \(L(B)\) of
content \(u-x\). Now for fixed \(B\) applying \(\eta\) to
the blocks and right fillings gives the right expansions of
\(B\) where, in computing \(v\), we count \(|x|\) extra
\(\ell\)'s and count each barred letter as an \(\ell\).
We also count a minus sign for each barred letter.

To see this, fix the right content \(y\) in \(\eta\).
By Claim~\ref{cl:gamma} there are \(|B|-|y|\) barred
letters in a right expansion of \(B\). For the block
and filling in \(R(A)\) we have \(|y|=|A|\) so that
\(|B|-|y|\) is the size of the block, i.e., \(\#J\).
In particular \(\eta\) pairs expansions having more than
\(\ell\) barred letters among themselves.

In each completed right expansion of \(B\), if row \(\ell\) is
nonempty, switch \(\ell\) and \(\bar\ell\) in its last box.
Otherwise do so at the first occurrence of either letter,
if any. This changes the sign. Both letters are available
since in the first case the underline under \(\ell\)
has just been moved into the first period and in the second
it never leaves that period.

There remain the pairs for which \(B_\ell=0\) and the right
expansion uses no \(\ell,\ell'\) or \(\bar\ell\). Delete row
\(\ell\) of both fillings and delete \(\ell\) from \(\pi\).
Writing \(X=(B_1,\ldots,B_{\ell-1})\), we have a filling in
\(L(X)\) and a right expansion of \(X\). At each step, \(h\) is one
less than at the corresponding step for \(B\). Only \(\bar\ell\)
disappears from the list of available barred letters, and each
remaining barred letter contributes one less dinv.

By \(\eta\) these right expansions are matched with blocks
taking some \(A\) to \(X\) together with fillings in \(R(A)\).
As \(X\) varies, \(\phi\) matches the blocks and left fillings
with fillings in \(L(A)\) together with sets of indices.

Prime \(x_i\) precisely when \(i\) belongs to the subset just
obtained from \(\phi\). Use the resulting column as the last column
of the array.
Each prime restores one minus sign and one dinv and the
last entry \(x_\ell=u_\ell\) is unprimed. Since the number
of bars left after the switch is \(v_\ell-|x|\), the column
sum is \(v_\ell\). Removing the sizes of its entries from
\(u\) leaves the content of the left filling followed
by a zero. By induction \(\zeta\) applied to the two fillings
gives the rest of the array.
\end{proof}

\begin{definition}\label{def:transfer}
For words \(u,v\) of \(\ell\) nonnegative integers define a
\emph{transfer} from \(u\) to \(v\) to be a strictly upper
triangular array \(T\) of footnotes such that \(v_i\) is
\(u_i\) plus the sum of column \(i\) less the sum of row
\(i\), for \(1\le i\le\ell\). Define \(\dinv(T)\) to be
the sum of the values in \(T\).
\end{definition}

\begin{claim}\label{cl:beta}
Fix \(u,v\). Consider pairs consisting of a transfer from
\(u\) to \(w\) and an array in \(\mathcal K(w,v)\), where \(w\)
varies. There is a sign-changing involution \(\beta\) preserving
dinv on these pairs except for the zero transfer and the
diagonal array with diagonal \(u\) when \(u=v\).
\end{claim}
\begin{proof}
Let \(T,K\) be the two arrays. Take the lexicographically last
\((i,j)\), \(i<j\), at which at least one array has a footnote
of positive size. If \(T_{ij}\) is primed remove the prime
and increase the value of \(K_{ij}\) by one. Otherwise if
\(K_{ij}\) has positive value decrease it by one and prime
\(T_{ij}\). If neither is possible repeat these two tests
with the roles of \(K\) and \(T\) interchanged. Adjust
\(K_{jj}\) to keep the sum of column \(j\) of \(K\) unchanged.

Since row \(j\) of both arrays is zero beyond the diagonal,
\(K_{jj}\) is \(u_j\) plus the sum of column \(j\) of \(T\).
This still holds after the change, and row \(i\) of \(K\)
loses what row \(j\) gains or vice versa.
The two sizes at \((i,j)\) add to the same number as before,
as do the value in \(T\) and the number of primes in \(K\)
at that position.
\end{proof}

\begin{claim}\label{cl:psi}
Fix \(A,B,\pi\) with \(|A|=|B|\). Consider triples consisting
of a filling in \(R(B)\), a filling in \(L(A)\) and a transfer
from the content of the first to the content of the second.
There is a sign-changing involution \(\psi\) preserving dinv
on these triples except for the triple with zero transfer
and only \(j\)'s in each row \(j\) when \(A=B\).
\end{claim}
\begin{proof}
We prove the claim by induction on \(A\) in decreasing
lexicographic order for fixed \(|A|\). If \(A=B\) the
indicated triple is the only one since the right filling
and transfer can only increase indices and the left filling
can only decrease them.

Suppose \(A\ne B\). Consider the triples with \(A\) replaced
by any \(X\), together with a filling in \(R(X)\) of content
\(A\). Applying \(\zeta\) to the two fillings on \(X\) and
then \(\beta\) to the transfer and the resulting array gives
a signed matching with the fillings in \(R(B)\) of content \(A\).

Even after excluding \(X=A\), we obtain a signed matching with the
fillings in \(R(B)\) of content \(A\). Indeed, in a filling in
\(R(X)\) of content \(A\)
the first row \(j\) having an entry other than \(j\) gives
\(A_j<X_j\) since no subsequent row can contain a \(j\). Thus for
\(X\ne A\) we have \(X\) lexicographically larger than \(A\)
and applying \(\psi\) by induction to the triple leaves
the fillings in \(R(B)\) of content \(A\) coming from
\(X=B\).

Cancelling the second matching against the first gives the
desired involution since there is just one filling in
\(R(A)\) of content \(A\).
\end{proof}

\begin{claim}\label{cl:slope}
Let \(b,\pi\) be as in the Introduction. For fixed \(A\)
of length \(m-1\) there is a signed matching between
\(R(b+(0,A))\) using \(\pi\) and \(R(A)\) using \(\pi\)
with \(m\) deleted. It preserves content if a content \(v\)
in the second set is counted as \(b+(0,v)\).
\end{claim}
\begin{proof}
Given a filling in \(R(b+(0,A))\) look at the last \(b_j\) boxes of each
row \(j\). In the first row where these are not all \(j\)'s,
apply Claim~\ref{cl:switch} to the last of them not containing
a \(j\). If there is no such row delete the last \(b_j\)
boxes of each row \(j\), omit row 1 and decrease all indices
by one.

To see this, set \(f_i=s-p(m-i)-H_i\) and give the
\((k+1)\)st copy of \(i\) in \(P\) the value \(k+f_i\).
By the definition of \(b\),
\[
 b_1+f_1=s-p(m-1)<p,\qquad b_i+f_i=p+f_{i-1}\quad (i>1).
\]
On coming to any of the last \(b_j\) boxes in row \(j\)
we move the underline to one of the first \(b_j\) copies
of \(j\), of value less than \(p\), while each larger
underlined letter \(i\) still has value at least \(b_i+f_i\).
Thus Claim~\ref{cl:switch} applies, and the same rule selects the
same box in the resulting filling.

In filling the remaining boxes we need only compare
underlined letters \(i>1\). Replacing the \((b_i+k)\)th
copy of \(i\) by the \(k\)th copy of \(i-1\) in the new
periodic word lowers all the values being compared by
\(p\), preserving dinv.
\end{proof}

\begin{definition}\label{def:archive}
Define an \emph{archive} for \(b\) as follows
(cf.~\cite{HawkesDyck}). Start with \(b_i\) stones in pile \(i\) for
\(1\le i\le m\). For \(j=2,\ldots,m\), in order,
choose a \emph{record} of footnotes
\[
                  r_j=[t_{j-1},\ldots,t_1,q_1,\ldots,q_{j-1}]
\]
with \(q_{j-1}\) unprimed. Move from each pile \(i<j\) to
pile \(j\) as many stones as the sum of the sizes of \(t_i,q_i\).
The archive consists of records permitting all these moves and
a word \(w\) on \(1,\ldots,m\) having one \(i\) for each stone
left in pile \(i\). Let \(C(w)=\{k:1\le k<n,\ w_k\le w_{k+1}\}\).
Define the sign to be \((-1)^{\#\text{ primes}}\), the area
to be the sum of the sizes in the second halves of the records
and the dinv to be the sum of the values in the first halves
plus the number of primes in the second halves.
\end{definition}

\begin{claim}\label{cl:archive}
For fixed \(S\subseteq\{i:1\le i<n\}\) there is
a signed matching between the car words with \(\ides(c)\subseteq S\)
and the archives for \(b\) with \(C(w)\subseteq S\).
\end{claim}
\begin{proof}
Fix the area \(e\). As in Claim~\ref{cl:chain} take blocks
of sizes \(d_1,\ldots,d_k\) starting with \((A,0)\), where
\(|A|=e\), but allow them to end at any \(Z\). Take also a
filling in \(R(b+(0,A))\), a filling in \(L(Z)\) and a transfer
\(T\) from the content of the first to that of the second.
Applying \(\psi\) leaves just the sequences of blocks ending
at \(b+(0,A)\), giving the desired car words by
Claim~\ref{cl:chain}.

On the other hand, apply \(\phi\) to the blocks in reverse order,
each time using the current left filling. This matches the blocks
and left filling with a filling in \(L((A,0))\) and a \(d_i\)-subset
of \(\{1,\ldots,m\}\) for each \(i\).
Read each subset in decreasing order and concatenate the
resulting words in the original order of the blocks to
obtain a word \(w\) with \(C(w)\subseteq S\).

Deleting the empty last row gives the fillings in \(L(A)\).
By Claim~\ref{cl:slope} the right fillings are matched with
the fillings in \(R(A)\). Both now use \(\pi\) with \(m\)
deleted. Let \(u\) and \(v\) be the contents of the left and right
fillings, respectively, and let \(\rho\) be the content of \(w\). Thus
\(T\) takes \(b+(0,v)\) to \((u,0)+\rho\). For fixed \(u,v\),
\(\zeta\) matches these pairs, as \(A\) varies, with the
arrays \(K\in\mathcal K(u,v)\).

For \(2\le j\le m\), set
\(r_j=[T_{j-1,j},\ldots,T_{1,j},K_{1,j-1},\ldots,K_{j-1,j-1}]\).
The second halves of the records remove \((u,0)\) stones
from the piles and add \((0,v)\). The condition on \(T\)
therefore says precisely that \(\rho\) gives the final
pile sizes, which suffices since each pile receives all
its stones before giving any away.
Conversely, cutting \(w\) at \(S\) recovers the subsets and
the records give back both arrays. Clearly the area is
\(|u|=e\) and the sign and dinv are preserved.
\end{proof}

\begin{claim}\label{cl:exact}
For fixed \(J\subseteq\{i:1\le i<n\}\) there is
a signed matching between the car words with \(\ides(c)=J\)
and the archives for \(b\) with \(C(w)=J\).
\end{claim}
\begin{proof}
We prove the claim by induction on \(\#J\). In
Claim~\ref{cl:archive} with \(S=J\), the matchings already
obtained for the proper subsets of \(J\) cancel all but the
two sets in question.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix \(J\). In each record of an archive with \(C(w)=J\)
reverse the order of the values, leaving the primes in place
and \(w\) unchanged. Since \(t_i,q_i\) exchange values, their
combined size is unchanged. This is a sign-preserving involution
interchanging area and dinv.

By Claim~\ref{cl:exact} the positive archives correspond
bijectively to the union of the car words with \(\ides(c)=J\)
and the negative archives. By Garsia--Milne~\cite{GM} cancelling
the involution on the negative archives against that on this
union gives the desired involution.
\end{proof}

\begin{corollary}\label{cor:lines}
For two lines as in Definition~\ref{def:cars} with the same
slope word there is a bijection between their car words
preserving area, dinv and \(\ides\).
\end{corollary}
\begin{proof}
For each \(J\) the matchings of Claim~\ref{cl:exact}
for the two lines are with the same set of archives.
Composing the first matching with the inverse of the second
by Garsia--Milne~\cite{GM} gives the desired bijection.
\end{proof}

\begin{corollary}\label{cor:rational}
Theorem~\ref{th:main} and Corollary~\ref{cor:lines} hold
also for rational slopes, taking larger indices first in
case of ties in Definition~\ref{def:stats}. They hold as well for
\(\dinv^*,\ides^*\) defined by taking smaller indices first. For
each line independently, choose one tie-breaking rule for both
statistics.
\end{corollary}
\begin{proof}
Only Claim~\ref{cl:slope} uses the order given by the line.
At the switch in Claim~\ref{cl:slope}, the newly underlined \(j\)
still has value strictly less than \(p\), and adding \(p\) to the
values and one to the indices
preserves either order of ties.
\end{proof}

\begin{remark}[Relationship to the shuffle theorem]
Taking larger \(i\) first in a tie, the car words correspond
bijectively to paths from \((0,n)\)
to \((m-1,0)\) with south and east steps weakly below \(y+px=s\),
the south steps labelled \(1,\ldots,n\) increasingly down each
column. Label \(k\) occurs at \(x=m-c_k\). Two lines admit the
same paths precisely when they have the same slope word. Here
\(\area\) counts cells between the path and the highest path,
which enters column \(m-i\) at height \(H_i\), and
\(\ides\) is the inverse descent set of the word obtained by
reading the labels in decreasing order of the positions \(E_k\) of
Definition~\ref{def:stats}. The path dinv counts cells between the
path and the axes with \(l<p(a+1)\) and \(pa\le l+1\). Within this
region, \(a\) counts cells farther east in the same row and \(l\)
counts cells farther north in the same column. Then \(\dinv(c)\) is
the path dinv less
the number of pairs of labels \(i<j\) with \(0<E_i-E_j<m\).

For \(p\) irrational as in~\cite[Section 5.4]{BHMPS}, the
combinatorial side of the shuffle theorem~\cite[(133)]{BHMPS} is
\(\sum_{c\in\PF_{r,s}}t^{\area(c)}q^{\dinv(c)}F_{n,\ides(c)}\),
where \(F_{n,J}\) is Gessel's fundamental quasisymmetric function
with strict increases required at \(J\). For each fixed inverse
descent set the sum of \(t^{\area}q^{\dinv}\) is symmetric in
\(q,t\) and depends only on \(b\). Taking the full inverse descent
set gives the same result for unlabelled paths with path dinv.
For \(s=n,\ p=n/r\) with \(n,r\) positive integers, reflection in
\(y=n/2\) with labels retained gives the \((r,n)\)-parking functions
of~\cite[Definitions 1--7]{QR}, preserving \(\area,\dinv,\ides\)
even when \(r,n\) have a common factor.
\end{remark}

\end{document}